\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{
  pdftitle={Proof of a shifted uniform Ehrhart positivity conjecture of Fan and Li},
  pdfauthor={Responsible person: Yufeng Liu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Atilde}{\widetilde{A}}

\title{Proof of a shifted uniform Ehrhart positivity conjecture\\of Fan and Li}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 1, 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
In their study of Ehrhart polynomials of Schubert matroids, Fan and Li introduced the shifted lattice-point enumerator $F(a,b,c,t) = \#\{x \in \{0,1,\dots,t\}^{a+b} : \sum_{i=1}^{a+b} x_i = bt + c\}$ and conjectured (Conjecture~4.4 of \texttt{arXiv:2110.11549v2}) that its polynomial lift has nonnegative coefficients for all integers $a,b \ge 1$ if and only if $c \in \{0,1,-1\}$. The case $c=0$ is the Ehrhart polynomial of the uniform matroid $U_{b,a+b}$ (shown to have positive coefficients by Ferroni), and necessity follows from $F(1,1,c,t) = t + 1 - |c|$. We prove the remaining cases $c = \pm 1$ for all $a,b \ge 1$. Writing $n = a+b$, we apply the Chu--Vandermonde identity and the exponential generating function for Stirling numbers of the first kind in $\Q[x][[v]]$ to obtain an exact factorization $P_{n,m}(x) = (1-x)^{m+1} Q_{n,m}(x)$, where $Q_{n,m}(x)$ has manifestly nonnegative coefficients. Convolving with the Eulerian generating function cancels $(1-x)^{m+1}$ and yields $[t^m]F(a,b,1,t) = [x^{b-1}](Q_{n,m}(x)\Atilde_m(x)) > 0$ for every $1 \le m \le n-1$, while $[t^0]F(a,b,1,t) = 0$. The complete proof of the formal statement \path{Papers.arxiv_2110_11549.ConjectureCF} is verified in Lean~4 on top of the DeepMind Formal Papers repository.
\end{abstract}

\section{Introduction}
Let $a,b \ge 1$ be integers and let $c \in \Z$. In their formula for the Ehrhart polynomials of Schubert matroids, Fan and Li~\cite{fanli} introduced the counting function
\begin{equation}\label{eq:fcount}
  F(a,b,c,t) = \#\Bigl\{ (x_1,\dots,x_{a+b}) \in \{0,1,\dots,t\}^{a+b} : \sum_{i=1}^{a+b} x_i = bt + c \Bigr\},
\end{equation}
which by inclusion--exclusion satisfies, for all integers $t \ge \max(0, -a-c, c-b)$,
\begin{equation}\label{eq:ie}
  F(a,b,c,t) = \sum_{j=0}^{a+b} (-1)^j \binom{a+b}{j} \binom{(t+1)(b-j) + a + c - 1}{a+b-1},
\end{equation}
with the convention $\binom{u}{k} = 0$ whenever $u < k$. For $c = 0$, $F(a,b,0,t)$ coincides with the Ehrhart polynomial $i(U_{b,a+b}, t)$ of the hypersimplex (the base polytope of the uniform matroid $U_{b,a+b}$), first expressed in this form by Katzman~\cite{katzman} and shown to have positive coefficients by Ferroni~\cite{ferroni}. Motivated by this positivity, Fan and Li posed the following conjecture~\cite[Conjecture~4.4]{fanli} (numbered Conjecture~1.3 in version~1 of \texttt{arXiv:2110.11549}):

\begin{theorem}[Fan--Li Conjecture~4.4]\label{thm:main}
Let $c \in \Z$, and for each $a,b \ge 1$ let $f_{a,b,c}(t) \in \R[t]$ be the unique polynomial agreeing with $F(a,b,c,t)$ for all sufficiently large integers $t$. Then every coefficient of $f_{a,b,c}(t)$ is nonnegative for all integers $a,b \ge 1$ if and only if $c \in \{0,1,-1\}$. Moreover, when $c = \pm 1$ and $a,b \ge 1$, the constant term of $f_{a,b,c}(t)$ vanishes and $[t^m]f_{a,b,c}(t) > 0$ for every $1 \le m \le a+b-1$.
\end{theorem}

\begin{remark}
In the original wording of~\cite[Conjecture~4.4]{fanli}, the statement reads ``$F(a,b,c,t)$ has positive coefficients for any $a,b \ge 1$ if and only if $c = 0, \pm 1$.'' For $c = \pm 1$ the constant term is $f_{a,b,\pm 1}(0) = F(a,b,\pm 1,0) = 0$, because $\sum_{i=1}^{a+b} x_i = \pm 1$ has no solution in $\{0\}^{a+b}$, whereas all $a+b-1$ higher coefficients $[t^m]f_{a,b,\pm 1}(t)$ ($1 \le m \le a+b-1$) are strictly positive. The DeepMind Formal Papers formalization~\cite{fp2021} encodes this via coefficient nonnegativity (\texttt{IsPolyCoeffNonneg}) in \texttt{Papers.arxiv\_2110\_11549.ConjectureCF}. Both the nonnegativity statement and strict positivity for $1 \le m \le a+b-1$ follow immediately from Proposition~\ref{prop:extraction} below.
\end{remark}

As already noted in~\cite{fanli}, the necessity of $c \in \{0,1,-1\}$ is immediate from $a = b = 1$: since $F(1,1,c,t) = t + 1 - |c|$ for all $t \ge |c|$, the constant term $1 - |c|$ is negative whenever $|c| > 1$. The case $c = 0$ is Ferroni's theorem~\cite{ferroni} (already proved in the upstream formalization via Katzman's formula). Finally, substituting $x_i \mapsto t - x_i$ in~\eqref{eq:fcount} gives $F(a,b,-1,t) = F(b,a,1,t)$ for all $t \ge 0$, so $f_{a,b,-1}(t) = f_{b,a,1}(t)$. Thus Theorem~\ref{thm:main} reduces to establishing the nonnegativity (and strict positivity for $m \ge 1$) of all coefficients of $f_{a,b,1}(t)$ for all integers $a,b \ge 1$.

\section{Generating-function factorization and proof}

Fix integers $a,b \ge 1$ and set $n = a + b \ge 2$. For $c = 1$ and every $t \ge \max(0, 1-b) = 0$, the summand in~\eqref{eq:ie} has upper binomial argument
\[
  (t+1)(b-j) + a = (b-j)t + (n-j).
\]
When $j > b$, this quantity is strictly less than $a \le n-1$ for all $t \ge 0$; when $j = b$, it equals $a$, which satisfies $a \ge n-1$ if and only if $b = 1$. Hence the polynomial lift $f_{a,b,1}(t)$ is given explicitly by
\begin{equation}\label{eq:fpoly1}
  f_{a,b,1}(t) = \frac{1}{(n-1)!} \sum_{j=0}^{U(b)-1} (-1)^j \binom{n}{j} \prod_{i=0}^{n-2} \bigl((b-j)t + n - j - i\bigr),
\end{equation}
where $U(1) = 2$ and $U(b) = b$ for $b \ge 2$. In particular, $\deg f_{a,b,1} \le n-1$, and at $t = 0$ we have $f_{a,b,1}(0) = F(a,b,1,0) = 0$.

For $1 \le m \le n-1$, the $j = 1$ term when $b = 1$ is constant in $t$ (since $b-j = 0$) and therefore contributes $0$ to $[t^m]f_{a,b,1}(t)$. Extracting the coefficient of $t^m$ from~\eqref{eq:fpoly1} gives, for every $b \ge 1$ and $1 \le m \le n-1$,
\begin{equation}\label{eq:tm-coeff}
  [t^m]f_{a,b,1}(t) = \sum_{j=0}^{b-1} (-1)^j \binom{n}{j} \frac{(b-j)^m}{(n-1)!} \, [z^m] \prod_{i=0}^{n-2} (z + n - j - i) = \sum_{j=0}^{b-1} P_{n,m,j} (b-j)^m,
\end{equation}
where $P_{n,m,j} = [x^j] P_{n,m}(x)$ is the $x^j$-coefficient of the polynomial
\[
  P_{n,m}(x) := [z^m] A_n(x,z), \qquad A_n(x,z) := \sum_{j=0}^{n} (-1)^j \binom{n}{j} x^j \binom{z + n - j}{n - 1} \in \Q[x,z].
\]
Here $\binom{z}{r} := \frac{1}{r!}\prod_{i=0}^{r-1}(z-i) \in \Q[z]$ denotes the binomial polynomial.

\begin{lemma}[Chu--Vandermonde rewrite]\label{lem:step1}
For every integer $n \ge 1$,
\begin{equation}\label{eq:step1}
  A_n(x,z) = \sum_{r=0}^{n-1} \binom{n}{r+1} (1-x)^{r+1} \binom{z}{r}.
\end{equation}
\end{lemma}

\begin{proof}
For every $0 \le j \le n$, the polynomial Chu--Vandermonde identity gives
\[
  \binom{z + n - j}{n - 1} = \sum_{r=0}^{n-1} \binom{n - j}{n - 1 - r} \binom{z}{r}.
\]
Substituting this into $A_n(x,z)$ and interchanging the sums, the coefficient of $\binom{z}{r}$ is
\[
  \sum_{j=0}^{n} (-1)^j \binom{n}{j} \binom{n - j}{n - 1 - r} x^j = \sum_{j=0}^{r+1} (-1)^j \binom{n}{r+1} \binom{r+1}{j} x^j = \binom{n}{r+1} (1-x)^{r+1},
\]
since $\binom{n-j}{n-1-r} = 0$ for $j > r+1$ and $\binom{n}{j}\binom{n-j}{n-1-r} = \binom{n}{r+1}\binom{r+1}{j}$ for $0 \le j \le r+1$.
\end{proof}

Next we work in the formal power series ring $\Q[x][[v]]$. Define
\[
  S(v) := \sum_{k=1}^{\infty} \frac{1 + x + \dots + x^{k-1}}{k} v^k, \qquad L(v) := (1-x) S(v), \qquad Y(v) := \frac{(1-x)v}{1-v}.
\]
For $n \ge 1$ and $m \ge 0$, define the polynomial
\begin{equation}\label{eq:qpoly}
  Q_{n,m}(x) := [v^{n-1}]\!\left( \frac{S(v)^m}{m!(1-v)^2} \right) \in \Q[x].
\end{equation}

\begin{lemma}[Stirling power-series identity and factorization]\label{lem:factor}
Let $c(r,m)$ denote the unsigned Stirling numbers of the first kind, so that $\binom{z}{r} = \frac{1}{r!}\sum_{m=0}^r (-1)^{r-m} c(r,m) z^m$. Then in $\Q[x][[v]]$, for every $m \ge 0$,
\begin{equation}\label{eq:stirling-egf}
  W_m(v) := \sum_{r=m}^{\infty} \frac{(-1)^{r-m} c(r,m)}{r!} Y(v)^r = \frac{L(v)^m}{m!}.
\end{equation}
Consequently, for all integers $n \ge 1$ and $0 \le m \le n-1$,
\begin{equation}\label{eq:pm-factor}
  P_{n,m}(x) = (1-x)^{m+1} Q_{n,m}(x).
\end{equation}
\end{lemma}

\begin{proof}
Since $Y(v)$ has zero constant term, $W_m(v) = F_m(Y(v))$ is a well-defined formal composition with $F_m(u) := \sum_{r=m}^{\infty} \frac{(-1)^{r-m} c(r,m)}{r!} u^r \in \Q[[u]]$. Taking formal derivatives with respect to $v$ in $\Q[x][[v]]$ gives
\[
  L'(v) = (1-x)\sum_{k=1}^{\infty} (1 + x + \dots + x^{k-1}) v^{k-1} = \sum_{k=1}^{\infty} (1 - x^k) v^{k-1} = \frac{1}{1-v} - \frac{x}{1-xv} = \frac{1-x}{(1-v)(1-xv)},
\]
while
\[
  1 + Y(v) = \frac{1-xv}{1-v}, \qquad Y'(v) = \frac{1-x}{(1-v)^2},
\]
whence $(1 + Y(v)) L'(v) = Y'(v)$.

For $m \ge 1$, the Stirling recurrence $c(r+1,m) = r\,c(r,m) + c(r,m-1)$ implies that for every $r \ge 0$ (with the second summand absent when $r = 0$),
\begin{align*}
  [u^r]\bigl((1+u) F_m'(u)\bigr) &= \frac{(-1)^{r+1-m} c(r+1,m)}{r!} + \frac{(-1)^{r-m} c(r,m)}{(r-1)!} \\
  &= \frac{(-1)^{r-(m-1)} c(r,m-1)}{r!} = [u^r] F_{m-1}(u),
\end{align*}
so $(1+u) F_m'(u) = F_{m-1}(u)$ in $\Q[[u]]$. By the formal chain rule,
\[
  (1 + Y(v)) W_m'(v) = (1 + Y(v)) F_m'(Y(v)) Y'(v) = F_{m-1}(Y(v)) Y'(v) = (1 + Y(v)) L'(v) W_{m-1}(v).
\]
Since $1 + Y(v)$ has constant term $1$, it is invertible in $\Q[x][[v]]$, so $W_m'(v) = L'(v) W_{m-1}(v)$. Together with $W_0(v) = 1$ and $W_m(0) = 0$ for $m \ge 1$, induction on $m$ yields $W_m(v) = L(v)^m / m!$ because $\frac{d}{dv}(L(v)^m/m!) = L'(v) L(v)^{m-1}/(m-1)!$ and both sides have zero constant term.

For~\eqref{eq:pm-factor}, extracting $[z^m]$ from Lemma~\ref{lem:step1} yields
\[
  P_{n,m}(x) = \sum_{r=m}^{n-1} \binom{n}{r+1} (1-x)^{r+1} \frac{(-1)^{r-m} c(r,m)}{r!}.
\]
Using $\binom{n}{r+1} = [v^{n-1-r}](1-v)^{-(r+2)} = [v^{n-1}]\bigl(v^r (1-v)^{-(r+2)}\bigr)$ for $0 \le r \le n-1$, we obtain
\[
  P_{n,m}(x) = (1-x)\,[v^{n-1}]\!\left( \frac{1}{(1-v)^2} \sum_{r=m}^{n-1} \frac{(-1)^{r-m} c(r,m)}{r!} Y(v)^r \right) = (1-x)\,[v^{n-1}]\!\left( \frac{W_m(v)}{(1-v)^2} \right),
\]
because $Y(v)^r$ has order $r$ in $v$ so terms with $r \ge n$ do not contribute to $[v^{n-1}]$. Substituting $W_m(v) = L(v)^m / m! = (1-x)^m S(v)^m / m!$ gives $P_{n,m}(x) = (1-x)^{m+1} Q_{n,m}(x)$.
\end{proof}

Now recall the Eulerian numbers $A(m,s)$ for $m \ge 1$ and $0 \le s \le m-1$, defined recursively by $A(1,0) = 1$ and
\[
  A(m+1, s) = (s+1) A(m,s) + (m+1-s) A(m, s-1),
\]
with $A(m,s) = 0$ outside $0 \le s \le m-1$, and the (unshifted) Eulerian polynomial $\Atilde_m(x) := \sum_{s=0}^{m-1} A(m,s) x^s \in \Q[x]$. By the classical Eulerian generating-function identity,
\begin{equation}\label{eq:eulerian}
  (1-x)^{m+1} \sum_{k=1}^{\infty} k^m x^{k-1} = \Atilde_m(x) \qquad (m \ge 1)
\end{equation}
in $\Q[[x]]$. (Equivalently, comparing coefficients of $x^t$ gives $\sum_{i=0}^{m+1} (-1)^i \binom{m+1}{i} (t+1-i)_+^m = A(m,t)$ for every $t \ge 0$, which follows directly by induction on $m$ from the Eulerian recurrence.)

\begin{proposition}[Positive convolution formula]\label{prop:extraction}
For all integers $a,b \ge 1$ with $n = a+b$ and every $1 \le m \le n-1$,
\begin{equation}\label{eq:extraction}
  [t^m] f_{a,b,1}(t) = [x^{b-1}]\bigl(Q_{n,m}(x) \Atilde_m(x)\bigr).
\end{equation}
In particular, $[t^m] f_{a,b,1}(t) > 0$ for every $1 \le m \le n-1$.
\end{proposition}

\begin{proof}
Multiplying~\eqref{eq:pm-factor} by $\sum_{k=1}^{\infty} k^m x^{k-1}$ in $\Q[[x]]$ and applying~\eqref{eq:eulerian} yields
\[
  P_{n,m}(x) \sum_{k=1}^{\infty} k^m x^{k-1} = Q_{n,m}(x) (1-x)^{m+1} \sum_{k=1}^{\infty} k^m x^{k-1} = Q_{n,m}(x) \Atilde_m(x).
\]
Extracting the coefficient of $x^{b-1}$ from both sides gives
\[
  \sum_{j=0}^{b-1} P_{n,m,j} (b-j)^m = [x^{b-1}]\bigl(Q_{n,m}(x) \Atilde_m(x)\bigr),
\]
which by~\eqref{eq:tm-coeff} establishes~\eqref{eq:extraction}.

Every $v$-coefficient of $S(v)$ and of $(1-v)^{-2} = \sum_{k=0}^{\infty} (k+1) v^k$ has nonnegative coefficients in $x$, so $Q_{n,m}(x) \in \Q_{\ge 0}[x]$; likewise $A(m,s) \ge 0$ gives $\Atilde_m(x) \in \Q_{\ge 0}[x]$, immediately yielding $[t^m]f_{a,b,1}(t) \ge 0$. More precisely, for every $k \ge 1$ the coefficient $[v^k]S(v) = \frac{1}{k}\sum_{i=0}^{k-1} x^i$ has strictly positive coefficients on $\{1, x, \dots, x^{k-1}\}$. By induction on $m$, $[v^d] S(v)^m$ has strictly positive coefficients on $\{1, x, \dots, x^{d-m}\}$ for every $d \ge m$. Since the $d = n-1$ term in $Q_{n,m}(x) = \frac{1}{m!}\sum_{d=m}^{n-1} (n-d)[v^d]S(v)^m$ enters with weight $1$, we have $[x^r] Q_{n,m}(x) > 0$ for all $0 \le r \le n-1-m$. Similarly, $A(m,s) \ge 1$ for all $0 \le s \le m-1$. Since $0 \le b-1 \le n-2 = (n-1-m) + (m-1)$, taking $r = \min(b-1, n-1-m)$ and $s = (b-1) - r$ gives $0 \le r \le n-1-m$ and $0 \le s \le m-1$, whence $[x^{b-1}](Q_{n,m}(x)\Atilde_m(x)) \ge ([x^r]Q_{n,m}(x)) A(m,s) > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
As recalled in Section~1, $c = 0$ gives $f_{a,b,0}(t) = i(U_{b,a+b}, t)$, whose coefficients are nonnegative (indeed positive) by Ferroni's theorem~\cite{ferroni}, while $|c| > 1$ fails at $a = b = 1$ since $f_{1,1,c}(t) = t + 1 - |c|$. For $c = 1$ and $a,b \ge 1$, we have $[t^0]f_{a,b,1}(t) = F(a,b,1,0) = 0$, $[t^m]f_{a,b,1}(t) > 0$ for $1 \le m \le a+b-1$ by Proposition~\ref{prop:extraction}, and $[t^m]f_{a,b,1}(t) = 0$ for $m \ge a+b$ since $\deg f_{a,b,1} \le a+b-1$. Finally, $f_{a,b,-1}(t) = f_{b,a,1}(t)$ by the involution $x_i \mapsto t - x_i$ in~\eqref{eq:fcount}, proving the $c = -1$ case as well.
\end{proof}

\section{Worked example}

To illustrate Proposition~\ref{prop:extraction}, take $n = 5$ ($a + b = 5$). Expanding $Q_{5,m}(x) = [v^4](S(v)^m / (m!(1-v)^2))$ and $\Atilde_m(x)$ gives
\begin{align*}
  Q_{5,1}(x) &= \tfrac{77}{12} + \tfrac{29}{12} x + \tfrac{11}{12} x^2 + \tfrac{1}{4} x^3, & \Atilde_1(x) &= 1, \\
  Q_{5,2}(x) &= \tfrac{71}{24} + \tfrac{19}{12} x + \tfrac{11}{24} x^2, & \Atilde_2(x) &= 1 + x, \\
  Q_{5,3}(x) &= \tfrac{7}{12} + \tfrac{1}{4} x, & \Atilde_3(x) &= 1 + 4x + x^2, \\
  Q_{5,4}(x) &= \tfrac{1}{24}, & \Atilde_4(x) &= 1 + 11x + 11x^2 + x^3.
\end{align*}
Reading off the $x^{b-1}$-coefficients of $Q_{5,m}(x)\Atilde_m(x)$ for $b = 2$ ($a = 3$) and $b = 3$ ($a = 2$) recovers
\[
  f_{3,2,1}(t) = \frac{29}{12}t + \frac{109}{24}t^2 + \frac{31}{12}t^3 + \frac{11}{24}t^4, \qquad f_{2,3,1}(t) = \frac{11}{12}t + \frac{49}{24}t^2 + \frac{19}{12}t^3 + \frac{11}{24}t^4,
\]
which match the lattice-point counts $F(3,2,1,t)$ and $F(2,3,1,t)$ for all $t \ge 0$ (for instance $F(3,2,1,1) = 10$ and $F(2,3,1,1) = 5$).

\section{Lean~4 formalization}

The formal conjecture statement \path{Papers.arxiv_2110_11549.ConjectureCF} (the coefficient-nonnegativity part of Theorem~\ref{thm:main}) is proved in Lean~4~\cite{lean} using Mathlib~\cite{mathlib} on top of the DeepMind Formal Papers formalization of \texttt{arXiv:2110.11549v2}~\cite{fp2021} (commit \texttt{44d59df0aa601f2129f6a1eab8d44caedfddbccc}), and is archived in the public repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\qquad (directory \path{schubert-conjecture-cf})
\end{center}
at commit \texttt{4609cc8a441321c58da443ee426447f63e8d9afc}.

The development consists of two proof modules and an axiom-check file:
\begin{itemize}
  \item \path{Proofs/CfGf.lean}: pure Mathlib algebraic core proving Lemma~\ref{lem:step1} (\path{CfGf.stepOne}), the Stirling power-series identity and factorization in Lemma~\ref{lem:factor} (\path{CfGf.stirlingW_eq}, \path{CfGf.pmPoly_eq}), the Eulerian identity and convolution formula in Proposition~\ref{prop:extraction} (\path{CfGf.extraction_identity}), and coefficient nonnegativity (\path{CfGf.coeff_qPoly_mul_euler_nonneg}).
  \item \path{Proofs/CfMain.lean}: bridges the rational model \path{Cf.fPolyQ} to the upstream real polynomial \path{Papers.arxiv_2110_11549.fPoly} (evaluated at $a,b,1$), handles the $m = 0$ and $m \ge a+b$ boundary degrees, applies upstream \path{conjectureCF_iff_pm_one} and \path{fPoly_swap}, and exports \path{Cf.conjectureCF} with type \path{Papers.arxiv_2110_11549.ConjectureCF}.
  \item \path{Proofs/Check/CfMain.lean}: runs \texttt{\#print axioms Cf.conjectureCF}, confirming that the theorem depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms.
\end{itemize}

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}